\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,top=27mm,bottom=28mm,left=28mm,right=28mm,
            headheight=14pt,headsep=6mm]{geometry}
\usepackage{fancyhdr}
\usepackage[hidelinks,unicode,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Uniform multipoint Chowla correlations with multiplicative twists over every fixed finite field},
 pdfauthor={Sihan Chen},pdfkeywords={Chowla conjecture, multiplicative functions, finite fields, Mobius function, polynomial rings}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\C}{\mathbb C}
\newcommand{\one}{\mathbf 1}
\newcommand{\M}{\mathcal M}
\newcommand{\Prm}{\mathcal P}
\newcommand{\cT}{\mathcal T}
\newcommand{\cD}{\mathcal D}
\newcommand{\cL}{\mathcal L}
\newcommand{\cV}{\mathcal V}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\pd}[1]{\left(#1\right)_{\!+}}
\DeclareMathOperator{\Car}{Car}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\Res}{Res}
\newcommand{\authoremail}{\href{mailto:3565586261@qq.com}{\texttt{3565586261@qq.com}}}
\title{\bfseries\LARGE Uniform multipoint Chowla correlations with\\
multiplicative twists over every fixed finite field}
\author{Sihan Chen}
\date{}
\begin{document}
\maketitle
\vspace{-2.1em}
\begin{quote}\small
\noindent\textit{Note to readers.}
As time did not permit a detailed review of the literature, readers
who find extensive or substantive overlap with their own work are
invited to contact the author at \authoremail.
\end{quote}
\begin{abstract}
Let \(q\) be fixed and let \(F\) range over the monic polynomials of
degree \(n\) in \(\F_q[t]\). We prove that the ordinary average of
a product of shifted M\"obius or Liouville functions tends to zero,
uniformly over distinct shifts of degree less than \(n\). Only one
factor needs to be a sign. At the other shifts we allow arbitrary
one-bounded multiplicative functions, which may depend on \(n\).
The estimate persists under polynomial phases of bounded additive
degree. We first select a positive proportion of polynomials by a
smoothness condition on a rational derivative. A mixed moment
calculation gives cancellation after the entire pattern of selected
positions is specified. Sparse sampling of the other factors then
reduces the correlation to a maximum over a short list. In
characteristic three the density estimate uses a second moment
over primitive polynomial triples and an exact cancellation for
truncated common divisors of their cross products.
\end{abstract}

\section{Results and organization}\label{sec:intro}

Fix a finite field \(k=\F_q\) of characteristic \(p\), and write
\(R=k[t]\), \(V_n=\{x\in R:\deg x<n\}\), \(\M_n=t^n+V_n\).
We put \(\deg 0=-\infty\). Primes and divisors are monic,
\(\Prm_d\) denotes the primes of degree \(d\), and \(|A|=q^{\deg A}\)
for \(A\ne0\). Expectations on finite sets use the uniform measure
unless indicated otherwise. Write
\[
 \lambda(F)=(-1)^{\Omega(F)},\qquad
 \mu(F)=\lambda(F)\one_{\{F\ {\rm squarefree}\}},
\]
where \(\Omega\) counts prime factors with multiplicity. A multiplicative
function on the monics takes the value \(1\) at \(1\) and preserves
products of coprime arguments. We call a function one-bounded if its
modulus is at most one.

\begin{theorem}[Uniform correlations]\label{main}
Fix \(r,s\ge0\) and monic polynomials \(A_0,\ldots,A_r\).
For \(0\le i\le r\) let \(L_i(F)=A_i F+B_i\), where
\[
 \deg B_i<n+\deg A_i,\qquad
 A_0B_i-A_iB_0\ne0\quad(1\le i\le r).
\]
For \(\nu=\mu\) or \(\lambda\) we have
\begin{equation}\label{eq:main}
 \sup_{B_i,f_i,\Psi}\left|
 \E_{F\in\M_n}\nu(L_0(F))\Psi(F)\prod_{i=1}^r f_i(L_i(F))
 \right|=o(1)\qquad(n\to\infty).
\end{equation}
Here \(f_i\) are one-bounded multiplicative functions and \(\Psi\)
is a phase of additive degree at most \(s\) on \(\M_n\). The
supremum is simultaneous. The forms other than \(L_0\) may
coincide.
\end{theorem}

A phase is a circle-valued function. Its additive degree is at most
\(s\) if every \((s+1)\)-fold difference is identically one,
where \(\Delta_h\Psi(F)=\Psi(F+h)\overline{\Psi(F)}\) for \(h\in V_n\).
This definition includes nonclassical phases in small characteristic.

\begin{corollary}[Ordinary Chowla averages]\label{chowla}
For every fixed \(l\ge1\), uniformly in pairwise distinct
\(h_1,\ldots,h_l\in V_n\) and \(\nu_i\in\{\mu,\lambda\}\),
\[
 q^{-n}\sum_{F\in\M_n}\prod_{i=1}^l\nu_i(F+h_i)=o(1).
\]
For any prescribed \(\epsilon_i\in\{-1,1\}\), the probability that
\(\lambda(F+h_i)=\epsilon_i\) for every \(i\) is \(2^{-l}+o(1)\).
\end{corollary}
\begin{proof}
Use Theorem~\ref{main} with all \(A_i=1\) and constant phase.
Expand the product of \((1+\epsilon_i\lambda(F+h_i))/2\) for the
second assertion.
\end{proof}

\begin{corollary}[Gowers norms]\label{gowers}
For each fixed \(a\ge2\), the function inside the expectation
in \eqref{eq:main} has \(U^a(V_n)\)-norm \(o(1)\) in the
coordinates \(F=t^n+x\), with the same uniformity.
\end{corollary}
We prove this directly by expanding the cube in Section~\ref{sec:end}.
Our estimates are qualitative. In particular, they give no uniform
rate as the number of shifts grows or as the field varies.

\subsection{Context and attribution}
For the limit with \(n\) fixed and \(q\) growing, see Carmon and
Rudnick~\cite{CR} and Carmon~\cite{Car}. For the fixed-field
limit, Sawin and Shusterman~\cite[Theorem 1.3]{SS} proved a
power saving for M\"obius correlations under a size condition on
the field in odd characteristic. Their use of derivatives to
obtain character sums is central to the problem. Klurman,
Mangerel and Ter\"av\"ainen~\cite{KMT} proved a two-point
logarithmic Elliott theorem for function fields. The average
in \eqref{eq:main} is over a single degree. For a related geometric
approach to two-point M\"obius sums in odd characteristic, see
Gou, Wang and Xu~\cite[Section 7]{GWX}.

For a single M\"obius factor against additive phases, see
Bienvenu and L\^e~\cite{BL} for the linear and quadratic cases
and Meilin~\cite{Meilin} for higher degrees under a characteristic
condition. Meilin~\cite{Meilin2} also treats general aperiodic
multiplicative functions. Mili\'cevi\'c and Ran{\dj}elovi\'c~\cite{MR}
give power savings for M\"obius against phases of degree less
than \(p\) over \(\F_p[t]\). In \eqref{eq:main} there is no
restriction relating \(s\) to \(p\), and we do not obtain a
power saving.

In characteristic two, Conn~\cite{Conn} obtained a power saving for
fixed shifts in a large-field range. For sums on special
short intervals see also R.~Chen~\cite{RChen}.
Wang, Du and Song~\cite{WDS}
proved fixed-shift cancellation over every field of characteristic
two, with a fibrewise estimate for M\"obius products. Their
Theorem~3.1 gives the local trace formula relevant here. Du then
proved exponential bounds for varying shifts, for either sign and
with a linear twist~\cite[Theorem 1.1]{Du}. These results already
cover the corresponding pure sign questions in their stated ranges.
Our interest in this characteristic is the freedom to choose the
other multiplicative factors. We explain the direct deduction of
the required sign input from Du's theorem and also give a proof
using the same selection as in odd characteristic.

The critical polynomial, the use of smooth products with a free
factor, the ternary cross product argument and the local calculation
modulo eight have antecedents in the author's work on polynomial
Goldbach representations~\cite{Chen}. We give proofs for the
fixed-denominator estimates used here. In particular, our denominator
may have fixed small prime factors, and the lower bound must be
independent of the prescribed finite data. The construction of the
divisors and the idea of sampling a small proportion of the required
values are adapted from Vojdanovski~\cite[Lemma 8 and the sampling
argument]{Voj}. We use no integer correlation estimate or hypothesis
on zeros of number-field \(L\)-functions.

\subsection{The mechanism}
The difficulty with a smoothness condition is that a positive
one-point density does not imply any useful lower bound for
simultaneous smoothness at many translates. We will only need
one-point density. To see why, imagine first that a collection
of signs is replaced by zeros at some positions. If every mixed
moment involving a first power and any number of squares vanishes,
then, given the positions of the zeros, the remaining signs are
independent and fair. The squares in this test are essential.

Sections~\ref{sec:select}--\ref{sec:moments} construct such a
selection with asymptotically vanishing mixed moments. The
density argument is given in Sections~\ref{sec:density}--\ref{sec:many}.
Section~\ref{sec:finite} converts the moment assertion to an estimate
for a finite maximum. Sections~\ref{sec:divisors} and~\ref{sec:sample}
produce the finite list over which this maximum is taken. Averages
over the selection parameters recover the original sign in
Section~\ref{sec:finish}. Section~\ref{sec:end} passes to affine
forms and general factors, and then inserts the phase by differencing.
The characteristic-two local proof is in Appendix~\ref{app:two}.

\section{Selecting signs by a rational derivative}\label{sec:select}

For a fixed modulus \(J\ne0\) and integer \(h\ge0\), the
\emph{data of type \((J,h)\)} of a monic polynomial of degree \(m\)
are its residue modulo \(J\) and its coefficients at
\(t^{m-1},\ldots,t^{m-h}\). We take \(J\) monic. For large \(m\)
the classes are cosets of \(J V_{m-\deg J-h}\). A test of fixed
type may change with \(m\), but its modulus and the number of
leading coefficients are fixed.

Fix \(0<\theta<1/(100p)\). For a squarefree \(D\in\M_b\) and
\(P\in\M_m\) with \(p\nmid m-b\), define
\begin{equation}\label{critical}
 W(D,P)=DP'-D'P=D^2(P/D)',\qquad
 K_D(P)=(m-b)^{-1}W(D,P).
\end{equation}
The inverse is taken in \(k\). The polynomial \(K_D(P)\) is
monic of degree \(m+b-1\). Put
\[
 G_D(P)=\one_{\{(K_D(P),D)=1,\ \deg\pi\le\theta m
                         \text{ for every prime }\pi\mid K_D(P)\}},
 \qquad Y_D(P)=\mu(P)G_D(P).
\]
We call the prime degree condition smoothness. Adding \(Dz^p\)
to \(P\) preserves \(W(D,P)\). This invariance will be used twice,
first in Fourier projection and later in character sums.

\begin{proposition}[Density on fixed classes]\label{density}
Let \(D\) be fixed as above, \(I=M^p\) with \((M,D)=1\), and
\(p\mid h\). On every class of type \((I,h)\) in \(\M_m\),
\begin{equation}\label{densityeq}
 \E(G_D\mid I,h)\ \ge\
 c(q,\theta)\prod_{\pi\mid D}(1-|\pi|^{-1})
\end{equation}
for all sufficiently large \(m\) with \(p\nmid m-b\). The
positive constant is independent of \(D,I,h\). The threshold
for \(m\) may depend on all three.
\end{proposition}

\begin{proposition}[Mixed moments]\label{moment}
Fix \(D\), the number \(l\ge1\) of shifts and a data type.
Let \(L_i\in V_m\) satisfy \(W(D,L_i-L_j)\ne0\) for \(i\ne j\).
If \(e_i\in\{1,2\}\) and at least one \(e_i=1\), then
\begin{equation}\label{momenteq}
 \E_{P\in\M_m} B(P)\prod_{i=1}^lY_D(P+L_i)^{e_i}=o(1)
\end{equation}
uniformly in the shifts and in one-bounded tests \(B\) of the
given type, along \(p\nmid m-b\).
\end{proposition}

We first show how varying \(D\) recovers a weight bounded away
from zero. This explains the uniformity required of
Proposition~\ref{density}.

\begin{lemma}[Projection]\label{proj}
Fix \(T\ge1\) and an integer \(j\) sufficiently large in terms of
\(q\). Given at most \(T\) nonzero polynomials \(L\in V_m\),
for all sufficiently large \(m\) one can choose a nonempty family
\(\cD\) of squarefree monics of a common degree \(b\), with
\(p\nmid m-b\), such that \(W(D,L)\ne0\) for every \(D\in\cD\)
and every listed \(L\). The union of possible families is contained
in a finite pool depending only on \(T,j,q\). Put
\[
 \begin{gathered}
 M=\lcm_{\deg B\le j,\ B\ {\rm monic}} B,\qquad I=M^p,\qquad h=p(j+1),\\
 g=\E_{D\in\cD}G_D,\qquad g_0=\E(g\mid I,h).
 \end{gathered}
\]
Then
\begin{equation}\label{projeq}
 \inf g_0\ge c(q,\theta)/2,\qquad
 \norm{g-g_0}_{L^2(\M_m)}\ll_q (j q^{-j})^{1/2}.
\end{equation}
\end{lemma}

\begin{proof}
Take \(b\) from two consecutive sufficiently large integers exceeding
\(\deg I+p\), so that \(p\nmid m-b\). In \(\M_b\) the proportion
coprime to \(M\) equals
\(\prod_{\deg\pi\le j}(1-|\pi|^{-1})\asymp_q 1/j\).
Here and below we use the prime polynomial estimate
\(\#\Prm_d=q^d/d+O_q(q^{d/2}/d)\), which follows by inverting
\(q^d=\sum_{e\mid d}e\#\Prm_e\) (see also~\cite{Rosen}).
The probability of a square of a prime of degree \(>j\) dividing
a uniform \(D\), and the expected sum of \(|\pi|^{-1}\) over
such prime divisors, are both at most
\(\sum_{\deg\pi>j}|\pi|^{-2}\ll_q q^{-j}\).
Consequently a proportion \(\gg_q 1/j\) is squarefree, coprime
to \(I\), and satisfies \(\prod_{\pi\mid D}(1-|\pi|^{-1})\ge1/2\).

The kernel of differentiation on \(k(t)\) is \(k(t)^p\), as
one sees in the basis \(1,t,\ldots,t^{p-1}\) over \(k(t)^p\).
Thus \(W(D,L)=0\) implies that \(L/D\) is a \(p\)-th power.
For nonzero \(L\) its prime valuations modulo \(p\) determine at
most one squarefree monic \(D\). Take both candidate degrees large
enough that deleting \(T\) choices leaves \(\gg_q q^b/j\)
denominators. The first bound in \eqref{projeq} now follows from
Proposition~\ref{density}, with a common threshold for a finite pool.

To prove the second bound set \(c=\lceil(m-b)/p\rceil\). Use a
fixed nontrivial additive character of \(k\) composed with
\(k\)-linear functionals \(w:V_m\to k\) to index the Fourier
characters of \(\M_m-t^m\). Write
\[
 r(w)=\rank_k\big(w(t^{i+pa})\big)_{0\le i<b,\ 0\le a<c}.
\]
Invariance under \(D V_c^p=\{Dz^p:z\in V_c\}\) forces
\(w(Dt^{pa})=0\) for \(a<c\) whenever \(\widehat G_D(w)\ne0\).
Indeed the coefficients of \(z^p\) at the multiples of \(p\)
run independently over \(k\). These are affine linear conditions
of rank \(r(w)\) on the \(b\) free coefficients of the monic \(D\).
By Cauchy--Schwarz restricted to the possible denominators,
\[
 |\widehat g(w)|^2
 \ll_q j q^{-r(w)}\E_{D\in\cD}|\widehat G_D(w)|^2 .
\]
Summing over \(r(w)>j\) and applying Parseval gives \(O_q(jq^{-j})\).

If \(r(w)\le j\), each \(j+1\) consecutive columns have a relation.
For each \(0\le a<c-j\) it gives a nonzero \(Q\) of degree at most
\(j\) with \(w(t^{pa}Q^p V_b)=0\), using perfectness of \(k\).
Since \(Q^p\mid I\), this implies
\(w(t^{pa}I V_{b-\deg I})=0\).
The exponent intervals after removing \(I\) overlap, and the last
ends at \(p(c-j-1)+b-\deg I-1\ge m-h-\deg I-1\).
Thus \(w\) annihilates \(I V_{m-h-\deg I}\).
Averaging on its cosets keeps every such frequency. This proves
\eqref{projeq}.
\end{proof}

\section{Density and the factorization of a critical polynomial}\label{sec:density}

We prove Proposition~\ref{density}. In this section and the next
two we denote the input degree by \(n\). A subscript \(*\) on an
error term allows dependence on all fixed data. We keep this
dependence out of the positive density constant.

\subsection{The image, including its boundary conditions}
Write
\[
 L=n+b-1,\qquad L+(p-2)b=pa+r_0,\qquad 0\le r_0\le p-2 .
\]
The last inequality uses \(p\nmid n-b\). Every \(Z\in R\) has a
unique expansion \(Z=\sum_{i=0}^{p-1}t^i z_i^p\). Put
\(\Car(Z)=z_{p-1}\). This additive map satisfies
\(\Car(B^p Z)=B\Car(Z)\), and its kernel is the image of
differentiation on \(R\). By \eqref{critical},
\(D^{p-2}W(D,F)=D^p(F/D)'=(D^{p-1}F)'\).
Thus \(K_D(F)\) lies in
\[
 \cT=\{K\in\M_L:\Car(D^{p-2}K)=0\}.
\]

We record the coordinate calculation used several times below.
If \(A=\sum t^i x_i^p\) is monic of degree \(u'\), write
\(Z=\sum t^{p-1-i}y_i^p\). Then
\begin{equation}\label{dot}
 \Car(AZ)=\sum_{i=0}^{p-1} x_i y_i .
\end{equation}
Suppose \(u'+v'=pa'+r_0\). On \(Z\in V_{v'}\) the output lies
in \(V_{a'}\). If \(u'=pM_0+i_0\) with \(0\le i_0<p\), the
coordinate \(x_{i_0}\) is monic of degree \(M_0\), and the
free coordinate \(y_{i_0}\) runs through \(V_{a'-M_0}\) whenever
\(a'\ge M_0\). Indeed its available exponents in \(Z\) are
\(p-1-i_0+p d<v'\). The last of these, when present, is
\(v'-1-r_0\). Hence one may prescribe all output coefficients
from degree \(M_0\) through \(a'-1\) successively from the top.

For \(A=D^{p-2}\) the coordinates \(x_i\) are relatively prime,
since a common prime would give a \(p\)-th power factor.
For \(v'\) large all coordinates of \(y\) allow polynomials of
degree \(<M_0\). The other \(x_i\) generate the unit ideal modulo
\(x_{i_0}\), so we may first match any target modulo \(x_{i_0}\)
and divide the remainder by \(x_{i_0}\). When \(M_0=0\) the
single leading coordinate already suffices. This proves surjectivity.
In particular, for \(I=M^p\) and \(f=\deg I+h\), the differences
in any nonempty class of \(\cT\) are \(IZ\) with \(Z\in V_{L-f}\)
and \(\Car(D^{p-2}Z)=0\). Each such class has size
\begin{equation}\label{size}
                  q^{L-f-a+f/p}.
\end{equation}

On differences \(U\in V_n\), the kernel of \(W(D,U)\) consists
of \(D Z^p\) with \(\deg Z<\lceil(n-b)/p\rceil\). Indeed a
\(p\)-th power \(U/D\) cannot have a simple pole, and \(D\)
is squarefree. As \(I'=0\), \(W(D,IU)=I W(D,U)\). On a class
of inputs of type \((I,h)\), the image therefore lies in one
class of \(\cT\) of that same type and has size
\[
 q^{n-f-\lceil(n-f-b)/p\rceil}=q^{L-f-a+f/p}.
\]
All fibres have equal size by additivity. This proves uniformity
on the whole image class, including when some prescribed
coefficients vanish.

Since \(W(D,F)\equiv-D'F\bmod D\) and \((D,D')=1\), the
proportion coprime to \(D\) is exactly the product in
\eqref{densityeq}. In fact \(F\bmod D\) is uniform in the input
class by \((I,D)=1\). On the output side now refine the class
to modulus \(ID^p\). It suffices to prove a smooth proportion
bounded below by a constant depending only on \(q,\theta\) in
each nonempty refined class with a unit residue at \(D\).
Write \(I=M^p\) and \(f=\deg I+h\) for the refined data from
now on. Formula~\eqref{size} still applies, as its derivation
on the output side required no coprimality.

\subsection{A bounded weight with exact local averages}\label{sec:weights}
We use the following two constructions for degrees \(u,v\)
whose ratios to \(n\) stay in a compact subinterval of
\((0,1)\), say \([1/4,3/4]\). There are numbers
\(0<2\rho<\rho_1<\theta\), depending only on \(\theta\),
with the following properties.
\begin{itemize}
\item There is a set \(\mathcal X_u\subset\M_u\) of size
\(\gg_{q,\theta} q^u/n\), consisting of squarefree products
of primes of degrees between \(\rho_1 n\) and \(\theta n\).
\item There is a nonnegative weight \(w\) on \(\M_v\), supported
on \(\theta n\)-smooth polynomials, with mean one and
\(\|w\|_\infty\ll_{q,\theta}1\). For every function \(\phi\)
of data of type \((J,h')\) with \(\deg J+h'\le\rho n\),
\begin{equation}\label{exact}
                 \E_{Y\in\M_v}(w(Y)-1)\phi(Y)=0 .
\end{equation}
\end{itemize}

Here are details of the degree choices. At each point of the compact
interval split the point into finitely many distinct positive
summands strictly below \(\theta\), and choose small disjoint open
intervals about them. All but the last summand can vary in smaller
intervals of positive length, with the last obtained by subtraction,
throughout a neighborhood of the point. Use a finite subcover,
then choose \(\rho_1\) smaller than all lower endpoints and
\(\rho\) so small that subtraction of any extra length in
\([\rho,2\rho]\) is allowed as well. One may shrink the neighborhoods
before taking the finite subcover to provide this margin.
For \(d\) summands there are \(\gg n^{d-1}\) integral length tuples
for \(X\) and, on including a free residual degree
\(e\in[\rho n,2\rho n]\), \(\gg n^d\) tuples for \(Y\).
For each tuple take one prime of each designated degree and,
for \(Y\), any monic residual factor of degree \(e\).
Factorization recovers the tuple and the factors, because the
intervals are disjoint and \(e<\rho_1n\). The prime polynomial
estimate gives \(\gg q^u/n\) choices for \(X\) and \(\gg q^v\)
for \(Y\), using just one admissible family of intervals for
each degree. Take \(w\) to be the indicator of the latter set
divided by its density.

To check \eqref{exact}, fix the tuple and the product of the
designated primes. This product is a unit modulo \(J\), and
multiplication by it acts triangularly with diagonal one on the
top coefficients of the free factor. The residue and top data
of a uniform monic of degree \(e\ge\deg J+h'\) are jointly uniform.
Thus the induced distribution of these data is exactly the same
as for a uniform \(Y\in\M_v\). Averaging gives \eqref{exact}.
The free factor is itself smooth since \(2\rho<\theta\).

\paragraph{Characteristic two.}
In this case \(L\) is even and \(\cT\) consists of squares
\(K=Y^2\), \(Y\in\M_{L/2}\). A nonempty class for \(K\) specifies
\(Y\bmod M\) and its next \(h/2\) coefficients. This follows from
\((Y_1-Y_2)^2\equiv0\bmod M^2\) and comparison of even exponents
at infinity. Apply \eqref{exact} to the indicator of this class
of \(Y\). The conditional mean of \(w\) is one, so its support
has conditional probability at least \(1/\|w\|_\infty\).
This proves the required bound for \(p=2\).

\subsection{Reduction for odd characteristic}\label{sec:reduce}
Factor \(K=XY\) with \(X\in\mathcal X_u\), \(Y\in\M_v\),
\(u+v=L\). We use the following ranges, each with \(\gg n\)
choices of \(u\). The constants may depend on \(q,\theta\).
\begin{align}
 p=3:\quad &v=a+j,\quad \alpha n\le j\le2\alpha n,
                  \qquad 0<\alpha<\min(\rho/40,1/100),\label{range3}\\
 p\ge5:\quad & 0.46n<u<0.48n .\label{range5}
\end{align}
Fix \(\alpha\) once in terms of \(\rho\). For all sufficiently
large \(n\), both normalized degrees lie in the range used above.
Set
\[
 A=D^{p-2}X=\sum_{i=0}^{p-1}t^i x_i^p,\qquad
 Y=\sum_{i=0}^{p-1}t^{p-1-i}y_i^p,\qquad u'=\deg A .
\]
The vector \(x\) is primitive, meaning that its components have
monic gcd one. Indeed \(X\) is squarefree and prime to the fixed
\(D I\) for large \(n\). The equation is \(x\cdot y=0\)
by~\eqref{dot}. Since \(u'+v=pa+r_0\) with \(r_0<p-1\),
this dot product belongs to \(V_a\), even with the monic terms.

For a given \(X\), the residue and leading coefficients imposed on
\(K\) prescribe one class \(\mathcal B_X\) of type \((I,h)\) for
\(Y\). This class depends only on the same data of \(X\).
Subtracting a fixed admissible \(K_*\) in the specified class of
\(\cT\) shows that for \(Y\in\mathcal B_X\)
\[
  \Car(AY)=\Car(D^{p-2}(XY-K_*))\in M V_{a-f/p}.
\]
The differences on the left run over
\(M\Car(A V_{v-f})\). Consequently surjectivity of
\begin{equation}\label{map}
        V_{v-f}\longrightarrow V_{a-f/p},\qquad Z\longmapsto\Car(AZ)
\end{equation}
gives exactly \(q^{v-f-a+f/p}\) unweighted solutions for \(Y\).
Cardinalities here can be computed in component coordinates, where
the map is \(k\)-linear.

In each of Sections~\ref{sec:three} and~\ref{sec:many} we prove
surjectivity for all but \(o_*(q^u/n)\) of our \(X\)'s and show
that on the retained set \(\mathcal X'_u\)
\begin{equation}\label{targeterror}
 \sum_{X\in\mathcal X'_u}\ \sum_{\substack{Y\in\M_v\\x\cdot y=0}}
        (w(Y)-1)\one_{\mathcal B_X}(Y)
           =o_*\big(q^{L-a-f+f/p}/n\big).
\end{equation}
It is enough to prove the error estimate with an exponential
saving for each of the boundedly many classes of \(X\) separately.
On such a class write \(W_0(Y)=(w(Y)-1)\one_{\mathcal B_X}(Y)\).
The crucial consequence of \eqref{exact} is
\begin{equation}\label{orth}
 \sum_{Y\in\M_v}W_0(Y)\phi(Y)=0
           \quad\text{if}\quad \deg J+h'+f\le\rho n
\end{equation}
for any test \(\phi\) of type \((J,h')\). Use the least common
multiple of the two moduli and the longer leading string.

\section{The density estimate in characteristic three}\label{sec:three}

Assume \(p=3\) and use \eqref{range3}. Write
\[
 u'=u+b=3m+i_0,\qquad v=3k_0+i_1,\qquad
 0\le i_0,i_1\le2,\qquad \Delta=2k_0-m .
\]
In this section \(m\) is the maximum component degree of \(x\).
The component \(x_{i_0}\) is monic of degree \(m\) and
\(\deg x_i\le m-\one_{i>i_0}\). The maximum component degree
of \(y\) is exactly \(k_0\). The two degree balances we need are
\begin{equation}\label{balances}
 \Delta=j+O(1),\qquad u+2j-2v=-j+O_*(1).
\end{equation}
Indeed \(u'+v=3a+r_0\) and \(v=a+j\) give
\(3\Delta=3j-r_0+i_0-2i_1\) and \(u=2a-j+r_0-b\).
In particular \(m>k_0\) for large \(n\). We use degree bounds
for whole triples only as upper bounds. In the cancellation step
we keep the exact monic restrictions.

\subsection{Relations and the unweighted main term}
For a vector \(z\in R^3\) write \(\deg z=\max_i\deg z_i\).
Two vectors are independent if they are independent over \(k(t)\).

\begin{lemma}\label{syz}
For a primitive triple \(z\) of degree \(d\), the module
\(\{u\in R^3:z\cdot u=0\}\) has a basis of degrees
\(r_1\le r_2\), with \(r_1+r_2=d\), such that the leading
coefficient vectors are independent over \(k\). Its space of
elements of degree at most \(s\) has dimension
\begin{equation}\label{relations}
                 \pd{s+1-r_1}+\pd{s+1-r_2},
                 \qquad x_+=\max(x,0).
\end{equation}
\end{lemma}
\begin{proof}
The row \(z\) maps \(R^3\) onto \(R\), hence its kernel is a
free direct summand of rank two. Adjoining a vector whose dot
product with \(z\) is one extends any kernel basis to a basis of
\(R^3\). Thus the cross product of the two kernel vectors is a
unit times \(z\). If their leading vectors are dependent, subtract
a scalar times a power of \(t\) times the shorter vector from the
longer one. This lowers the sum of degrees and preserves the basis.
At termination the cross product has degree \(r_1+r_2\). For
this basis the degree of a linear combination is the maximum of
the two shifted degrees, so counting the two coefficients proves
\eqref{relations}.
\end{proof}

Choose a fixed integer \(C_*> f+5\) and put \(s=k_0-C_*\).
All triples of degree at most \(s\) occur in the free coordinates
of \(V_{v-f}\) in \eqref{map}. We discard \(x\) with \(r_2>s\).
Each discarded \(x\) has a primitive relation of degree
\(r\le m-k_0+C_*\), by the lemma and division by the content of
a shortest relation. There are at most \(q^{3r+3}\) possible
relations of degree \(r\). For any fixed one, use the lemma again,
this time with the relation as the normal and \(m\) as the bound
on the unknown triple. Since both basis degrees are at most \(r\le m\),
there are \(q^{2m+2-r}\) possibilities for \(x\) before monicity.
Consequently the total number discarded is at most
\[
 \sum_{r\le m-k_0+C_*}q^{3r+3}q^{2m+2-r}
 \ll_* q^{4m-2k_0}=q^{u-j+O_*(1)},
\]
using \(3m=u+b-i_0\). This is \(o_*(q^u/n)\), as required.

For each retained \(x\), the image of the inner box of triples
under the dot product has dimension
\(3(s+1)-(2s+2-m)=s+1+m\), hence is all polynomials of
degree at most \(s+m\). The monic component \(x_{i_0}\), paired
with the full allowed coordinate of the multiplier, fills the
remaining output positions by the calculation after \eqref{dot}.
One first matches the output above degree \(s+m\) and then corrects
the lower coefficients with the inner box. This proves \eqref{map}
is onto.

\subsection{Why a second moment suffices}
Fix one class of \(X\) and its function \(W_0\) from \eqref{orth}.
Put
\[
 S(x)=\sum_{\substack{Y\in\M_v\\x\cdot y=0}} W_0(Y),\qquad
 \mathcal P=\{x:\textstyle\sum_{i=0}^2 t^i x_i^3\in\M_{u'},
                        \ \gcd(x_0,x_1,x_2)=1\}.
\]
We claim the stronger bound
\begin{equation}\label{square}
             q^{-2v}\sum_{x\in\mathcal P}|S(x)|^2
                         \le q^{-2j+o_*(n)} .
\end{equation}
We have enlarged the range of \(x\) only \emph{after} taking the
square. In particular \(W_0\) remains the same function throughout
this sum. The map \(X\mapsto x\) is injective, so Cauchy--Schwarz
bounds the contribution of this class to \eqref{targeterror} by
\(q^{u/2+v-j+o_*(n)}\). Relative to \(q^{u+j}\) this is
\(q^{-j/2+o_*(n)}\), by \eqref{balances}. The factor
\(nq^{f-f/3}\) is harmless because \(j\ge\alpha n\).

To prove \eqref{square}, expand the square. For each pair \(Y,Y'\)
the coefficient of \(W_0(Y)\overline{W_0(Y')}\) is the number
of \(x\in\mathcal P\) orthogonal to both \(y\) and \(y'\). In
the independent case it is vital to keep the weights until
the truncated divisibility conditions have been summed.

\paragraph{Proportional pairs.}
If the monic gcd of \(y\) has degree \(s\), the common primitive
direction has degree \(k_0-s\). Since both triples have degree
exactly \(k_0\), both scalar multipliers have degree \(s\).
There are at most \(q^{3(k_0-s)+3+2(s+1)}\) such pairs. For each,
\eqref{relations} gives at most \(q^{2m+2-k_0+s}\) normals \(x\).
Using boundedness of \(W_0\), summing over \(s\), and normalizing
by \(q^{2v}\) gives
\[
 \ll_{q,\theta} (k_0+1)q^{2m+2k_0-2v+7}
            = q^{-2j+O(\log n)}.
\]

\paragraph{Independent pairs and the monic condition.}
Let \(Z=y\times y'\ne0\) and let \(C\) be its monic content,
the gcd of its three coordinates. Every primitive normal is a
constant multiple of \(Z/C\). To see this, write a rational
multiple of \(Z/C\) in lowest terms. Integrality forces the
denominator to be a unit, and primitivity forces the numerator
to be a unit. Since \(x_{i_0}\) must be monic, the number of
allowed normals is zero or one. For \(0\le s\le\Delta\), let
\(T_s\) be the event given by
\begin{equation}\label{toptest}
 \deg Z_{i_0}=m+s,\qquad
 \deg Z_i\le m+s-\one_{i>i_0}\quad(0\le i\le2).
\end{equation}
It forces \(Z\ne0\) and singles out at most one \(s\). The number
of normals in \(\mathcal P\) is exactly
\(\sum_{0\le s\le\Delta}\one_{T_s}\one_{\deg C=s}\).
Indeed \(C\) is monic, and the nonzero leading coefficient of
\(Z_{i_0}\) fixes the unique scalar. The upper bound on \(s\)
comes from \(\deg Z_{i_0}\le2k_0\).

\paragraph{The truncated sum vanishes exactly.}
For nonzero \(Z\) use the identity
\begin{equation}\label{content}
 \one_{\deg C=s}
    =\sum_{\substack{B_1B_2\mid Z_i\ (0\le i\le2)\\
                     \deg B_1=s}}\mu(B_2).
\end{equation}
For fixed \(B_1\mid C\) the inner sum is one precisely when
\(B_1=C\), and is otherwise zero. Keep only
\(\deg(B_1B_2)\le2j\). For fixed \(Y',s,B_1,B_2\) put
\(B=B_1B_2\). The product of \(\one_{T_s}\) and the three
divisibility tests is defined on \emph{all} \(Y\in\M_v\),
since \(T_s\) excludes \(Z=0\). It reads the following data of \(Y\).
\begin{itemize}
\item The residue modulo \(B^3\) determines the three component
residues modulo \(B\). Indeed a change by \(B^3 Z_1\) changes
each component by \(B\) times the corresponding component of
\(Z_1\). This costs at most \(6j\) coefficients.
\item The tests in \eqref{toptest} require coefficients of each
\(Z_i\) in degrees at least \(m+s\). Since \(\deg y'_i\le k_0\),
only coefficients of \(y\) of degrees at least
\(m+s-k_0=k_0-\Delta+s\) can enter. Reading the first
\(3\Delta+3\) coefficients below the monic term of \(Y\)
certainly suffices, by \(v=3k_0+i_1\).
\end{itemize}
Thus the total length including the class defining \(W_0\) is
at most
\[
          6j+3\Delta+3+f\le 9j+O_*(1)<\rho n
\]
by \eqref{range3}. Equation~\eqref{orth} makes the sum over \(Y\)
zero for each fixed choice. In particular the number of retained
divisor tests causes no loss. We have not imposed any further
restriction on \(Y\) in this cancellation.

\paragraph{The tail of the content sum.}
Any omitted term has \(\deg C>2j\). Its primitive normal \(Z/C\)
has degree \(d\le2k_0-2j\). This is an upper bound for the entire
error after truncation, including pairs on which the original
exact content indicator was zero. For each \(d\) there are at most
\(q^{3d+3}\) possible primitive normals. Both relation degrees of
such a normal must be \(\le k_0\) if it admits two independent
relations \(y,y'\) of degree at most \(k_0\). Otherwise every such
relation would lie on one rational line. By \eqref{relations}
there are at most \(q^{2k_0+2-d}\) choices for each relation.

A nonzero polynomial of degree \(O(n)\) has \(q^{o(n)}\) monic
divisors uniformly. For example the primes of degree at most
\(\tfrac12\log_q n\) give at most \((O(n)+1)^{O_q(\sqrt n)}\)
choices, and the remaining primes occur with total multiplicity
\(O_q(n/\log n)\). The number of pairs \(B_1,B_2\) is bounded by
the square of this divisor bound for \(C\). The normalized tail is
therefore bounded by
\[
 q^{-2v+o_*(n)}\sum_{0\le d\le2k_0-2j}
           q^{3d+3}q^{\,2(2k_0+2-d)}
       \le q^{-2j+o_*(n)} .
\]
Together with the proportional pairs this proves \eqref{square}
and hence \eqref{targeterror} in characteristic three.

\section{Five or more components}\label{sec:many}

Suppose \(p\ge5\) and use \eqref{range5}. Retain all our \(X\)'s.
Since \(v-u'\gg n\), the free components of \(V_{v-f}\) each
have length greater than \(M_0=\lfloor u'/p\rfloor\). The
coordinates of \(A\) are relatively prime. Reducing first modulo
the monic component of degree \(M_0\) and then dividing, exactly
as after \eqref{dot}, proves surjectivity of \eqref{map}.

We give the finite recurrence estimate used for the error term.
It is useful to keep track of the end of the sequence, since
low rank can come entirely from the last coefficients.

\begin{lemma}[Hankel sequences]\label{hankel}
Let \((c_{i+j})_{0\le i<d_1,\ 0\le j<d_2}\) have rank
\(s<\min(d_1,d_2)\) over \(k\). For some \(0\le e\le s\) its
sequence of length \(d_1+d_2-1\) agrees, except possibly for
the last \(s-e\) terms, with the coefficients of
\(t^{-1},t^{-2},\ldots\) of \(P/Q\) at infinity, where \(Q\)
is monic of degree \(e\) and \(\deg P<e\). There are at most
\((s+1)q^{2s}\) such sequences.
\end{lemma}
\begin{proof}
Let \(e\) be the index of the first dependent column, starting
at zero. Its relation gives a monic recurrence
\(c_{i+e}+\sum_{j<e}Q_j c_{i+j}=0\) for \(0\le i<d_1\).
Extend the initial \(e\) terms by this recurrence. The series
of the extension, multiplied by \(Q=t^e+\sum_{j<e}Q_jt^j\),
has zero negative part and polynomial part \(P\) of degree
less than \(e\). For \(e=0\) use the zero extension. Agreement
holds for the first \(d_1+e\) terms. The first \(e\) columns
are independent already on the first \(e\) rows, because a
combination vanishing there would vanish everywhere by the
recurrence.

If the first discrepancy occurs at index \(h\), put
\(b'=d_1+d_2-1-h\). Subtract from each later column its
recurrence extension, a combination of the first \(e\)
columns. The resulting entries vanish for \(i+j<h\) and are
nonzero on \(i+j=h\). In the last
\(d'=\min(b',d_1-e)\) rows use columns
\(h-(d_1-1),\ldots,h-(d_1-d')\). These lie between \(e\)
and \(d_2-1\), vanish on the first \(e\) rows and form an
invertible anti-triangular minor on the chosen rows. Thus
\(s\ge e+d'\). Since \(s<d_1\), we have \(b'\le s-e\).
There are at most \(q^{2e}\) numerator-denominator choices
and \(q^{s-e}\) choices for the remaining terms for each \(e\).
\end{proof}

\subsection{Bilinear ranks}
Fix a class of \(X\) and expand \(\one_{x\cdot y=0}\) in
additive characters of \(V_a\). Choose a nontrivial character
\(\psi\) of \(k\). The characters have the form \(\psi\circ\ell\)
for \(k\)-linear functionals \(\ell\). For the summation over \(X\)
we may enlarge to all \(A\in\M_{u'}\), inserting the indicator
\(b_0(A)\) of the desired set of \(D^{p-2}X\)'s. After removal
of the factor \(q^{u'+v-a}\), the contribution to \eqref{targeterror}
is
\[
  \sum_{\ell\in V_a^\vee}
     \E_{A\in\M_{u'},\,Y\in\M_v}
      b_0(A)W_0(Y)\psi\big(\ell(x\cdot y)\big).
\]
The normalizing cost \(q^{u'-u}\) is fixed. We show that the
display is exponentially small.

Take \(c_i=\ell(t^i)\) for \(0\le i<a\). The free coefficients
of \(x\) and \(y\) each form independent uniform coordinates
in the enlarged boxes, as taking \(p\)-th roots is bijective.
On their differences the bilinear form is a direct sum of \(p\)
Hankel blocks. For coordinate \(i\) their side lengths are
\[
 d_{1i}=\#\{j\ge0:i+pj<u'\},\qquad
 d_{2i}=\#\{j\ge0:p-1-i+pj<v\}.
\]
The entries are \(c_{j+j'}\). Thus the lengths are \(u/p+O_*(1)\)
and \(v/p+O(1)\). Each block uses a prefix omitting only \(O_p(1)\)
terms. The affine terms from monicity may be absorbed into the two
bounded weights. For total rank \(R_0\), Cauchy--Schwarz in \(x\)
and orthogonality in its free coordinates bound this average
by \(O_{q,\theta}(q^{-R_0/2})\). Indeed, after Cauchy--Schwarz
has removed the \(x\)-weight, the square is bounded by a constant
times the probability that the difference of two independent
\(y\)'s belongs to the kernel. That probability is \(q^{-R_0}\).

For \(R_0\le0.43n\), a block has rank at most \(R_0/p\), strictly
smaller than either side for large \(n\). Lemma~\ref{hankel},
allowing for the choice of block and the missing terminal entries,
bounds the number of such functionals of rank \(R_0\) by
\(q^{2R_0/p+O_*(\log n)}\). For any fixed sufficiently small
\(\eta>0\) the contribution of \(\eta n<R_0\le0.43n\) is
exponentially small since \(1/2-2/p>0\). Above \(0.43n\)
the bound \(q^a q^{-0.215n}\) suffices because
\(a=n/p+O_*(1)\).

\subsection{Small ranks}
When \(R_0\le\eta n\), Lemma~\ref{hankel} gives for \(Z\in V_a\)
\[
 \ell(Z)=[t^{-1}]\frac{PZ}{Q}+\ell_{\rm top}(Z),
\]
where \(\deg Q\le\eta n\) and the second term uses at most
\(\eta n+O_p(1)\) top coefficients of \(Z\) in \(V_a\).
The first term depends only on \(Z\bmod Q\). For fixed \(x\),
taking \(Z=x\cdot y\), the residue is known from \(Y\bmod Q^p\)
by \eqref{dot}. A change of \(Y\) of degree less than \(v-pb'\)
changes \(\Car(AY)\) by an element of \(V_{a-b'}\).
Thus the terminal part costs at most \(p\eta n+O_p(1)\) top
coefficients of \(Y\). Choose \(2p\eta<\rho\). Then
\eqref{orth} makes the inner average in \(Y\) exactly zero,
including for the zero functional. This proves \eqref{targeterror}.

\subsection{Completion of the density bound}
For both ranges of odd characteristic, the count in
Section~\ref{sec:reduce} and \eqref{targeterror} give for each
admissible \(u\)
\[
 \sum_{X\in\mathcal X'_u}
 \ \sum_{\substack{Y\in\mathcal B_X\\ x\cdot y=0}} w(Y)
           \gg_{q,\theta} q^{L-a-f+f/p}/n .
\]
There are \(\gg_{q,\theta}n\) choices of \(u\). For a given \(K\)
the number of possibilities for \(X\) over all degrees together
is at most \(2^{L/(\rho_1 n)}\), since \(X\) is squarefree and
each of its prime factors has degree at least \(\rho_1 n\).
Also \(w\) is uniformly bounded. All products counted are smooth.
Dividing by \eqref{size} proves the required positive proportion,
independent of the fixed data. Restoring the coprimality factor
proves Proposition~\ref{density}.

\section{Cancellation on the selected fibres}\label{sec:moments}

We prove Proposition~\ref{moment}. In this section the degree of
the input is again \(m\). After translating \(P\) and renumbering
the shifts we may suppose \(L_1=0\) and \(e_1=1\). The data test
remains of the same type. Write \(P_i=P+L_i\) and
\(K_i=W(D,P_i)\), omitting the constant normalization.

\subsection{A character sum in odd characteristic}
First suppose \(p\) odd. We may restrict to \(G_D(P_i)=1\) for all
\(i\), since otherwise the product vanishes. Outside a set of
\emph{unconditional} probability \(o(1)\), \(K_1\) on this event
has a simple prime factor \(\pi_0\) of degree \(>\sqrt m\) dividing
none of \(K_2,\ldots,K_l\). Here are the three exceptional sets.

\paragraph{Common factors.}
A common prime with \(K_i\), \(i>1\), divides the nonzero
polynomial \(W(D,L_i)\) of degree \(O(m+b)\). To test one such
prime \(\pi\nmid D\), add \(DtZ^p\) to a uniform \(P\), with
\(Z\) independent and uniform in \(V_c\),
\(c=\lfloor m/(2p)\rfloor\). This preserves the uniform law and
adds \(Z^p\) to \(K_1/D^2\). Reduction of \(V_c\) modulo \(\pi\)
has \(q^{\min(c,\deg\pi)}\) equally likely outputs and Frobenius
is bijective on the residue field. The union bound for primes of
degree \(>\sqrt m\) is \(O_l((m+b)q^{-\lfloor\sqrt m\rfloor})\).

\paragraph{Small prime factors.}
For \(\pi\nmid D\), at a root \(\beta\) of \(\pi\), the first
\(d+1\) Taylor coefficients of \(P/D\) in \(t-\beta\) are
uniform and independent over \(k_\pi=R/(\pi)\) if
\((d+1)\deg\pi\le m\). Indeed the map from \(R/(\pi^{d+1})\)
to these Taylor polynomials is injective by conjugating the
root, hence bijective by cardinalities. Division by the unit
\(D\) preserves uniformity. Differentiation kills precisely
the indices divisible by \(p\), so
\[
      \PP(\pi^d\mid K_1)=|\pi|^{-d+\lfloor d/p\rfloor}.
\]
The expected sum of the degrees of distinct prime factors off
\(D\) up to \(\sqrt m\) is \(O_q(\sqrt m)\). For fixed large \(d\)
the probability that any such factor occurs at least \(d\) times
is at most \(\sum_\pi|\pi|^{-d+\lfloor d/p\rfloor}\), tending to
zero as \(d\to\infty\). On the complementary event multiply the
distinct-degree sum by \(d\) and apply Markov's inequality. Taking
\(m\to\infty\) first proves that these factors account for
\(o(m)\) degrees in probability.

\paragraph{Repeated large factors.}
Now add \(D(tU^p+t^2 Z^p)\) with \(U,Z\) independent and uniform
in \(V_c\). The new \(K_1/D^2\) is the old one plus
\(U^p+2tZ^p\). Its derivative is independent of \(U\) and
nonzero except for at most one \(Z\). Its numerator has degree
\(O(m+b)\). All repeated primes off \(D\) divide this numerator.
For each candidate of degree \(>\sqrt m\), vanishing of
\(K_1/D^2\) costs at most \(q^{-\lfloor\sqrt m\rfloor}\) in
\(U\). This proves the asserted exception bound. Since
\(\deg K_1=m+b-1\) and \((K_1,D)=1\) on the selected set, a
prime \(\pi_0\) as required exists outside these exceptions.

\subsection{Averaging on a fibre}
Choose the mark \(\pi_0\) by any deterministic rule depending
only on the \(K_i\). All restrictions just made can be expressed
in terms of these polynomials. If the test has type \((J,h)\),
average over
\[
 P\longmapsto P+DJ^p z^p,\qquad z\in V_c,\qquad
 c=\left\lceil\frac{m-h-b}{p}\right\rceil-\deg J.
\]
This new \(c=m/p+O_*(1)\) keeps the data and the critical
polynomials fixed. For large \(m\), \(\pi_0\nmid DJ\).
We may estimate the average over \(z\) for each starting \(P\).

Let \(A=P_i+DJ^p z^p\). In odd characteristic the
Vandermonde identity gives \(\mu(A)=(-1)^m\chi_k(\disc A)\),
where the quadratic character is extended by zero. Indeed, on
squarefree polynomials the Frobenius sign on the roots is
\((-1)^m\mu(A)\), and on the discriminant locus both sides
vanish. Since \(W(D,A)\equiv DA'\bmod A\),
\[
 \Res(A,K_i)=\Res(A,D)\Res(A,A').
\]
Here \(\Res(A,D)\) is constant and nonzero because
\((K_i,D)=1\) and \(A\) is fixed modulo \(D\).
Reversing the resultant and using
\(\chi_k\circ N_{k_\pi/k}=\chi_{k_\pi}\) expresses \(\mu(A)\),
up to a constant sign independent of \(z\), as
\[
           \prod_{\pi\mid K_i}
            \chi_{k_\pi}(A\bmod\pi)^{\ord_\pi K_i}.
\]
This identity retains the zeros, even for an even exponent.
At \(\pi_0\) only the first site occurs, with exponent one.
Its factor is a constant sign times
\(\chi_{k_{\pi_0}}(z+\beta_0)\) for a fixed \(\beta_0\), by
perfectness and invariance of the quadratic character under
Frobenius.

\subsection{Removing the other factors}\label{sec:remove}
Group the other distinct primes into blocks, each with product
\(T\) of degree \(\le c/2\). Greedy packing gives \(O_{p,l}(1)\)
blocks, since each prime degree is \(\le\theta m<c/4\) and their
total degree is at most \(l(m+b-1)\). A block factor is invariant
under the subgroup \(T V_{c-\deg T}\) of \(V_c\).
For any finite abelian group, subgroup \(U\), \(U\)-invariant
one-bounded \(A\) and function \(B\), Cauchy--Schwarz on the
cosets gives
\begin{equation}\label{cs}
 |\E_z A(z)B(z)|^2\le
 \E_{u\in U}\left|\E_z B(z+u)\overline{B(z)}\right|.
\end{equation}
Indeed the square is bounded by the mean square of the coset
averages of \(B\). After a difference, every remaining block
retains its own invariance. Iterating \eqref{cs} and using Jensen
for the earlier shifts bounds the \(2^d\)-th power of the original
absolute mean by the mean absolute complete average of the marked
factor differenced in \(d\) independent directions, one per block.

Each direction is uniform modulo \(\pi_0\), since \((T,\pi_0)=1\)
and \(c-\deg T\ge\deg\pi_0\). The base point is uniform as well.
Two distinct subset sums coincide modulo \(\pi_0\) with probability
\(1/|\pi_0|\), by conditioning on all but one direction. Except
on a set of probability \(O_d(1/|\pi_0|)\), the remaining average
is a complete quadratic character sum of a product of \(2^d\)
distinct linear factors. The Weil bound~\cite{Weil,LN} gives
\(O_d(|\pi_0|^{-1/2})\). This includes \(d=0\), when the linear
sum is zero. The number of square roots taken is bounded, so this
proves \eqref{momenteq} for odd \(p\). No estimate for the
probability of joint selection was used.

\subsection{Two routes in characteristic two}\label{sec:du}
Appendix~\ref{app:two} proves \eqref{momenteq} for the same
\(G_D\) in characteristic two. A reader using Du's
Theorem~1.1~\cite{Du} may instead bypass the entire selection
construction in that characteristic. In this alternative take
a single index with \(G=1,\ g=g_0=1,\ Y=\mu\). For the mixed
moment, replace each squared sign by the condition of having no
square prime factor of degree at most \(w\). The error is bounded
by \(l\sum_{\deg\pi>w}|\pi|^{-2}\). The remaining residue and
top-coefficient tests have finite Fourier expansions in additive
characters of \(V_m\), with bounded total coefficient mass for fixed
\(w\) and fixed data. Du's theorem applies to the nonempty list of
first powers, uniformly in distinct shifts. Let \(m\) tend to
infinity, then \(w\) to infinity. This proves the moment property
for this alternative choice. It is this property, together with
\eqref{projeq}, that is used below.

\section{From mixed moments to a finite maximum}\label{sec:finite}

We now work in every characteristic. Fix a positive integer
\(H_*\), a monic \(A\) and a projection parameter \(j\).
Let \(G\) be uniform in \(\M_N\) and let \(\cV\subset V_N\)
be any set of \(H\le H_*\) distinct positions. Set \(P_v=G+v\)
and \(m=N-2\deg A\). Choose the family in Lemma~\ref{proj} using
\(T=H_*^2\) and the list of nonzero differences
\begin{equation}\label{list}
     (v-v')/A^2\quad
   (v,v'\in\cV,\ v\ne v',\ A^2\mid v-v').
\end{equation}
These are in \(V_m\). For \(D\) in the family define
\[
 X_v=\one_{A^2\mid P_v}Y_D(P_v/A^2),\qquad
 c_v=\frac{\one_{A^2\mid P_v}}{g_0(P_v/A^2)} ,
\]
with both quantities defined as zero off the indicated slice.
In particular \(|c_v|\le C=2/c(q,\theta)\), enlarging \(C\)
to at least one if needed.

The \emph{record} of \(G\) consists of any fixed type of residue
and leading data, refined to include \(A^2\mid P_v\) and the
data for \(g_0(P_v/A^2)\) whenever the quotient is defined.
It suffices to include \(G\bmod A^2 I\) and the first \(h\)
leading coefficients of \(G\) in addition to the original data.
Indeed, division by a fixed monic is triangular at the top.
The shifts are deterministic and may change with \(N\).
Any quantity determined by the record may also use these shifts
and the fixed parameters, but it cannot require further information
about \(G\).

\begin{lemma}[Symmetrization]\label{sym}
Let \(E_v\) be independent uniform signs, independent of \(G\).
The total variation distance between the joint laws of
\[
       (\text{record},(X_v)_v)
       \quad\text{and}\quad
       (\text{record},(E_v X_v)_v)
\]
is \(o(1)\) as \(N\to\infty\) for fixed \(H_*,A,j\) and fixed
data type, uniformly over the allowed shifts and denominators.
\end{lemma}
\begin{proof}
On \(\{-1,0,1\}\) the indicators of the three values are
\(1-x^2,(x^2+x)/2,(x^2-x)/2\). Expand an arbitrary joint atom
using these identities and a record indicator. Terms with only
squares agree for the two laws. Terms containing a first power
vanish under the independent signs. We prove they are \(o(1)\)
under the original law.

For a nonempty sublist with positive exponents, the term is zero
unless all its positions are congruent modulo \(A^2\). When they are congruent,
fix one such position \(v_0\)
and restrict to \(A^2\mid G+v_0\), of probability \(|A|^{-2}\).
On this slice write \(G=A^2P-v_0\) with \(P\) uniform in \(\M_m\).
All participating quotients become \(P+(v-v_0)/A^2\).
Every record test pulls back to a fixed-type test of \(P\).
For the residue one can retain the full old modulus, and for
the leading coefficients multiplication by \(A^2\) is triangular.
Proposition~\ref{moment} applies by \eqref{list}. The number
of possible record states and sign vectors is bounded at this
stage, and the possible denominators form a finite pool. Summing
the errors over atoms proves the assertion.
\end{proof}

\begin{lemma}[Finite maximum]\label{maximum}
Let \(0\le W_v\le B\), \(\sum_v W_v\le H\), and a nonempty list
\(\mathcal A\) of \(K\) vectors in the closed unit polydisc
\(\C^{\cV}\) be determined by the record. For fixed \(B\),
\begin{equation}\label{maxeq}
 \E_G\max_{a\in\mathcal A}
 \left|H^{-1}\sum_v W_v c_v X_v a_v\right|
 \ \le\ C_1\E_G\sqrt{B\log(4K)/H}+o(1),
\end{equation}
where \(C_1\) depends only on \(C\). The assertion also holds after
averaging over independent auxiliary randomness used to define
the list.
\end{lemma}
\begin{proof}
The maximum is bounded by \(C\), so Lemma~\ref{sym} permits insertion
of independent signs with \(o(1)\) error uniformly in the list.
Now fix \(G\), hence also the support of \(X\), and any auxiliary
randomness. Each signed real or imaginary part of a fixed sum
has exponential moment at parameter \(t>0\) bounded by
\[
 \prod_v \exp(t^2 C^2 W_v^2/(2H^2))
      \le \exp(t^2 C^2 B/(2H)).
\]
This uses \(\cosh x\le\exp(x^2/2)\).
Sum over both signs of both parts for each vector and use Jensen
on the logarithm. The expected maximum modulus is at most
\(2\log(4K)/t+t C^2 B/H\). Optimize \(t\) and average.
The estimate controls a vector chosen by any rule, including a
rule using the signs, provided the whole list is available from
the record and the independent randomness.
\end{proof}

\section{A family of divisors of one degree}\label{sec:divisors}

Take a large integer \(Q\) and write \(u=\log Q\), with natural
logarithms. Put \(a=\lfloor Q^{1/5}\rfloor\) and let
\(\mathcal S\) consist of primes of degrees in
\([Q^{1/5},Q^{2/5}]\). Let \(\cL\subset\M_Q\) consist of products
of \(a\) distinct primes from \(\mathcal S\) and one prime of the
remaining degree. The remaining degree is at least \(Q-Q^{3/5}\),
so this last prime is uniquely identifiable for large \(Q\).
Define
\[
 \begin{gathered}
 \delta=|\cL|q^{-Q},\qquad w(P)=\#\{d\in\cL:d\mid P\},\\
 U=\exp((1/25-\gamma)u^2),\qquad V=\exp((1/25+\gamma)u^2),
 \end{gathered}
\]
where \(0<\gamma<1/25\) will be chosen later. This divisor count
\(w\) is unrelated to the smooth weight of Section~\ref{sec:weights}.
The parameters adapt the divisor sampling in~\cite[Lemma 8]{Voj}
to a single exact degree.

\begin{lemma}\label{concentration}
Let \(d\) be uniform in \(\cL\) and \(F\) independently uniform
in \(\M_n\). Then \(\log(1/\delta)=o(Q)\) and
\[
 \lim_{Q\to\infty}\ \limsup_{n\to\infty}
                \PP\big(w(dF)\notin[U,V]\big)=0.
\]
\end{lemma}
\begin{proof}
Write \(S=\sum_{\pi\in\mathcal S}|\pi|^{-1}
 = u/5+O_q(1)\), by the prime polynomial estimate. For a choice
of \(a\) distinct small factors the number of possible remaining
primes, after multiplication by \(q^{-Q}\), is comparable to
\(Q^{-1}\) times the reciprocal norm of the small product.
In \(a\) independent draws with masses \(1/(S|\pi|)\) the
probability of a collision is at most
\(\binom a2 q^{-Q^{1/5}}/S=o(1)\). Dividing the ordered count by
\(a!\) thus gives
\[
               \delta\asymp_q S^a/(Q a!).
\]
This proves the logarithmic bound.

For fixed \(d\), count the distinct primes of \(\mathcal S\)
outside \(d\) which divide \(F\). Their indicators are pairwise
independent once \(n\ge 2Q\), by the Chinese remainder theorem.
The sum has mean between \(S-aq^{-Q^{1/5}}\) and \(S\), and
variance at most \(S\). With probability \(1-o_Q(1)\) the number
of distinct small factors of \(dF\) is \(a+b\) with
\(|b-u/5|\le u^{3/4}\). Also \(dF\) has at most \(u\) distinct
prime factors of degrees in \([Q/2,Q]\) with probability
\(1-o_Q(1)\), by their bounded expected number. Consequently
\[
 w(dF)\le u\binom{a+b}{a},\qquad
 \log\binom{a+b}{a}=b\log a-\log(b!)+O(b^2/a)
                   =(1/25+o(1))u^2.
\]
This gives the upper bound. For a lower bound one must account
for the condition on the sum of the selected degrees.

Let \(P\) instead be uniform in \(\M_{n+Q}\) and
\(b_0=\lfloor u/5-u^{3/4}\rfloor\).
By summing over unordered subsets of \(a+b_0\) distinct primes,
the probability that \(P\) has at least this many small factors
is at most
\[
 \frac{S^{a+b_0}}{(a+b_0)!}
 \ll_q \delta Q(S/a)^{b_0}
 = \delta\exp\big((-1/25+o(1))u^2\big).
\]
The density of the law of \(dF\) relative to this uniform
law is exactly \(w(P)/\delta\), by counting preimages. On
\(w(P)<U\) this costs at most \(U/\delta\). The last display
therefore bounds the probability in the new law of having
the required small factors but fewer than \(U\) divisors by
\(\exp((-\gamma+o(1))u^2)\) up to a constant. The small-factor
count already proved disposes of the complement.
\end{proof}

\section{Sampling the other multiplicative factors}\label{sec:sample}

We first aim to prove, for fixed \(r\ge1\),
\begin{equation}\label{unittarget}
 T_n=\E_{F\in\M_n}\lambda(F)\,\omega(F)
                  \prod_{i=1}^r f_i(F+H_i)=o(1).
\end{equation}
Here \(0\ne H_i\in V_n\) need not be distinct, the \(f_i\) are
completely multiplicative of modulus one, and \(\omega\) is
a one-bounded function of the residue modulo a fixed polynomial
\(J_0\). All these choices are uniform with the modulus fixed.
The case \(r=0\) is included by inserting \(H_1=1,\ f_1=1\).

\subsection{One exact identity}
Put \(N=n+Q\). For these shifts choose the \(k\)-space
\[
 \cV=V_Q+\sum_{i=1}^r V_{Q+1}H_i\subset V_N,\qquad
       q^Q\le H=\#\cV\le H_*=q^{Q+r(Q+1)}.
\]
With \(G\in\M_N\), \(P_v=G+v\) and \(w_v=w(P_v)\) as above,
\begin{equation}\label{means}
       H^{-1}\sum_{v\in\cV}w_v=\delta,\qquad
       \#\{v:w_v\ge U\}\le H\delta/U .
\end{equation}
These statements hold for every \(G\), since \(V_Q\subset\cV\)
maps onto \(R/(d)\) for each \(d\in\cL\). If \(d\mid P_v\) set
\[
     \alpha_{v,d}=\lambda(d)\omega(P_v/d)
                           \prod_{i=1}^r\overline{f_i(d)} .
\]
The role of the spaces \(V_{Q+1}H_i\) becomes clear in the identity
\begin{equation}\label{ampl}
 T_n=\E_{G\in\M_N}\frac1H\sum_{v\in\cV}\lambda(P_v)\frac1\delta
       \sum_{\substack{d\in\cL\\d\mid P_v}}
           \alpha_{v,d}\prod_{i=1}^r f_i(P_{v+dH_i}).
\end{equation}
Indeed \(v+dH_i\in\cV\). For fixed \(v,d\), the event \(d\mid P_v\)
has probability \(q^{-Q}\), and conditional on it \(F=P_v/d\)
is uniform in \(\M_n\). Then \(P_{v+dH_i}=d(F+H_i)\).
Complete multiplicativity cancels the multiplier in every factor.
Summing \(q^{-Q}/\delta\) over \(d\in\cL\) gives one.

Call a position \(z\in\cV\) eligible if \(w_z\ge U\). Keep centers with \(U\le w_v\le V\)
and, at those centers, only rows \(d\mid P_v\) for which all
\(v+dH_i\) are eligible. For each \(i\), \(F+H_i\) has the uniform
law on \(\M_n\) independently of \(d\) in the preceding
parametrization. Lemma~\ref{concentration} and a union bound
over the \(r+1\) tests show that
\begin{equation}\label{eq:centres}
 T_n=\E_G\frac1H\sum_v W_v\lambda(P_v)b_v+\mathcal E_{n,Q},
 \qquad W_v=\frac{w_v}{\delta}\one_{\{U\le w_v\le V\}} ,
\end{equation}
where \(\lim_{Q\to\infty}\limsup_{n\to\infty}|\mathcal E_{n,Q}|=0\).
Here \(b_v\) is the sum of the retained row expressions
\(\alpha_{v,d}\prod_i f_i(P_{v+dH_i})\) divided by the
\emph{original} \(w_v\), and is zero off the retained centers.
In particular \(|b_v|\le1\). We have \(W_v\le B=V/\delta\) and
\(\sum_v W_v\le H\). All row indices, \(W_v\), eligibility tests
and \(\alpha_{v,d}\) are determined by the shifts and the residue
of \(G\) modulo \(\lcm_{d\in\cL}(d J_0)\). This modulus is fixed
before \(n\to\infty\). The values \(f_i(P_{v+dH_i})\) need not
be determined by that residue.

\subsection{The size of the list}
\begin{lemma}\label{sample}
Fix \(0<\epsilon<1\), and put \(\tau=U^{-1/(2r)}\).
There is a list \(\mathcal A\) of \(K\ge1\) vectors in the
closed unit polydisc, determined by the record just described
and an independent random mask. A vector \(a\) in that list
can be chosen using the actual function values so that, for
every \(G\),
\begin{align}
 \E_{\rm mask}\frac1H\sum_v W_v |a_v-b_v|
               &\le r\epsilon+(U\tau^r)^{-1/2},\label{cost}\\
 \E_{\rm mask}\log K&\le C_{r,\epsilon}\tau H\delta/U .\label{entropy}
\end{align}
\end{lemma}
\begin{proof}
Choose a finite \(\epsilon\)-net of the closed unit disc within
that disc. Replace each \(f_i(P_z)\) by a nearest net point.
Telescoping a product shows that this changes \(b_v\) by at most
\(r\epsilon\). Independently retain each indexed pair \((i,z)\)
with probability \(\tau\), using the retained entries only at
eligible \(z\). For each assignment of net points to these entries
form a vector as follows. For each center keep a row precisely when
all its \(r\) indexed pairs were retained by the mask. Multiply
its quantized expression by \(\tau^{-r}\), sum, divide by \(w_v\)
at active centers, and project each resulting value to the closed
disc by nearest-point projection. Set inactive coordinates to zero.
Enumerating all assignments gives the list. If the net has size
\(M_0\), its expected log cardinality is bounded by
\(r\tau(H\delta/U)\log M_0\) by \eqref{means}.

Use the actual quantized values for the selected vector.
Before projection the estimator is unbiased for the quantized
average. For a fixed center \(v\) the sets of indexed pairs used
by different rows are disjoint. Indeed a common pair would give
\(v+dH_i=v+eH_i\) for the same \(i\), forcing \(d=e\) in the
integral domain \(R\). Even if two shifts coincide they use
different indices. Each rescaled mask variable has variance
\(\tau^{-r}-1\), so the mean square error of the average at
an active center is at most \(1/(w_v\tau^r)\). Projection
cannot increase distance to the quantized average. Take square
roots and use \(\sum_v W_v\le H\) to get \eqref{cost}.
Independence between different centers is unnecessary.
\end{proof}

\section{Recovering the distinguished sign}\label{sec:finish}

We finish the proof of \eqref{unittarget}. Choose \(\gamma>0\)
so small that \(2\gamma<(1/25-\gamma)/(2r)\). Then
\begin{equation}\label{limitsQ}
 R_Q=\left(\frac{V}{q^Q\delta}+\frac{\tau V}{U}\right)^{1/2}
      \longrightarrow0,\qquad
 (U\tau^r)^{-1/2}=U^{-1/4}\longrightarrow0.
\end{equation}
The first term inside the parentheses uses \(\log(1/\delta)=o(Q)\).
The logarithm of the second is
\((2\gamma-(1/25-\gamma)/(2r))(\log Q)^2\).

In \eqref{eq:centres} replace \(b_v\) by the selected vector
from Lemma~\ref{sample} and average over the mask. The cost is
at most \(r\epsilon+U^{-1/4}\). Make this replacement before
introducing any selection \(G_D\). In particular the chosen
vector is independent of the subsequent choice of denominator
in the sense that the same vector is used for every \(D\).

\paragraph{Truncating the square part.}
We use the exact identity
\[
              \lambda(P)=\sum_{A^2\mid P}\mu(P/A^2).
\]
There is exactly one nonzero term, obtained by taking the exponent
of each prime in \(A\) to be half its exponent in \(P\), rounded
down. Truncate at \(\deg A\le J\). Under our weights the cost is
at most
\begin{equation}\label{squarecost}
             O_q(q^{-J})+(a+1)q^{-Q^{1/5}},
\end{equation}
where \(a=\lfloor Q^{1/5}\rfloor\) counts the small
prime factors of a multiplier. Indeed \(W_v\le w_v/\delta\),
and weighting a uniform \(P_v\) by \(w_v/\delta\) gives the
law of \(dF\) in Lemma~\ref{concentration}. The squarefree \(d\)
has a prime in common with \(F\) with probability at most the
second term. Otherwise every square divisor comes from \(F\).
The probability that some \(A^2\mid F\) with \(\deg A>J\) is
at most \(\sum_{d'>J}q^{d'}q^{-2d'}\).

\paragraph{Replacing the sign on a fixed slice.}
Fix \(A\) in this truncation and use Section~\ref{sec:finite}
with \(H_*=q^{Q+r(Q+1)}\), refining its record to include the
residue used in \eqref{ampl}. Write \(X_{v,D}\) for \(X_v\)
to display the dependence on \(D\). For \(A^2\mid P_v\) we have
\[
 \E_{D\in\cD} c_v X_{v,D}=
        \mu(P_v/A^2)\frac{g(P_v/A^2)}{g_0(P_v/A^2)} .
\]
On the other positions both sides are interpreted as zero.
For each \(v\), the conditional law of \(P_v/A^2\) on its
slice is uniform on \(\M_{N-2\deg A}\). Since \(W_v\le B=V/\delta\)
and \(|a_v|\le1\), Lemma~\ref{proj} and Cauchy--Schwarz show that
replacing the truncated summand by this denominator average in
the weighted correlation costs at most
\begin{equation}\label{replacement}
 B|A|^{-2}\E_{P\in\M_{N-2\deg A}}|1-g(P)/g_0(P)|
       \ll_{q,\theta} B|A|^{-2}\sqrt{j q^{-j}}.
\end{equation}
The average over \(D\) is taken \emph{before} taking absolute
values. Reversing this order would require each individual
selection to approximate the constant function.

\paragraph{The finite maximum and the order of limits.}
We can now apply the triangle inequality over \(D\).
For each denominator, Lemma~\ref{maximum}, Jensen's inequality
and \eqref{entropy} give
\begin{align}
 \E_{G,{\rm mask}}\left|\frac1H\sum_v W_v c_v X_{v,D}a_v\right|
 &\ll_{q,\theta,r,\epsilon}
  \left(\frac{V}{H\delta}+\frac{\tau V}{U}\right)^{1/2}
       +o_{n\to\infty}(1) \notag\\
 &\ll_{q,\theta,r,\epsilon} R_Q+o_{n\to\infty}(1).
 \label{small}
\end{align}
The term \(o(1)\) is for fixed \(Q,J,j,\epsilon\). In particular,
the numbers of positions and data states are already bounded
independently of \(n\). The constant on \(R_Q\) is independent
of \(A,j,D\) and of the number of data states. This follows from
the uniform lower bound on \(g_0\) in \eqref{projeq}. The list
and its chosen element were made before refining the record.

For clarity, put \(N_J=\sum_{e=0}^J q^e\) and
\(E_Q=\limsup_n|\mathcal E_{n,Q}|\), using the uniform version
of the latter error. Combining the bounds and using
\(\sum_A |A|^{-2}<\infty\) gives
\begin{align*}
 \limsup_{n\to\infty}|T_n|
 &\le E_Q+r\epsilon+U^{-1/4}
       +O_q(q^{-J})+(a+1)q^{-Q^{1/5}}\\
 &\quad+O_{q,\theta}(B\sqrt{j q^{-j}})
       +O_{q,\theta,r,\epsilon}(N_J R_Q).
\end{align*}
First let \(j\to\infty\) with \(Q,J,\epsilon\) fixed. Then let
\(Q\to\infty\) with \(J,\epsilon\) fixed, using \eqref{limitsQ}.
Finally let \(J\to\infty\) and \(\epsilon\downarrow0\).
The estimates are uniform in the shifts, in the unit functions
and in the bounded test on its fixed modulus. This proves
\eqref{unittarget}.

\section{Affine forms, general factors and phases}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{main}]
\emph{Affine forms with unit factors.}
First keep \(\nu=\lambda\), take \(\Psi=1\) and suppose all
\(f_i\) are completely multiplicative of modulus one. We allow
an additional one-bounded weight on \(F\) of fixed modulus \(J_0\).
Set
\[
 C=\prod_{i=0}^r A_i,\qquad D_i=C/A_i,\qquad P=CF+D_0B_0,
 \qquad H_i=D_iB_i-D_0B_0 .
\]
Then \(D_0 L_0(F)=P\) and \(D_i L_i(F)=P+H_i\).
For \(i\ge1\) each \(H_i\) is nonzero and has degree less than
\(n+\deg C\). The factors at \(D_i\) can be divided out, changing
the mean only by a unit scalar. The variable \(P\) runs over
exactly the monics of degree \(n+\deg C\) in the class
\(D_0B_0\bmod C\). Its density is \(1/|C|\). On this class
\(P\bmod CJ_0\) determines \(F\bmod J_0\). Extend the weight
by zero outside the class and multiply the full mean by
\(|C|\), a fixed constant. Apply \eqref{unittarget}
with modulus \(CJ_0\).

\medskip\noindent
\emph{Arbitrary multiplicative factors.}
Fix a cutoff \(w\) and an integer \(K\ge2\). Independently at each
site \(i\ge1\) and each prime \(\pi\) of degree \(>w\), choose
a random unit complex number of mean \(f_i(\pi)\). Such a variable
can be supported on two antipodal points of the circle.
Set its value at every smaller prime to one and extend completely
multiplicatively. Only finitely many primes are needed for each
input degree. Multiply by the product of the original local
values \(f_i(\pi^{\ord_\pi L_i(F)})\) for \(\deg\pi\le w\)
when all these valuations are \(<K\), using the value zero
otherwise. This is a one-bounded periodic weight of modulus
\(\prod_{\deg\pi\le w}\pi^K\).
The expectation over the random choices restores the desired
factors unless a prime of degree \(>w\) occurs at least twice
at one site, or a smaller valuation reaches \(K\).
For \(\nu=\mu\) impose squarefreeness of \(L_0\) at the small
primes in the same periodic weight and use
\(\mu(L_0)=\lambda(L_0)\mu^2(L_0)\).

Each \(L_i(F)\) is uniform in a residue class of density
\(|A_i|^{-1}\) among monics of its degree. Hence the total
error is at most
\[
 2\sum_{i=0}^r |A_i|
 \left(\sum_{\deg\pi>w}|\pi|^{-2}
                 +\sum_{\deg\pi\le w}|\pi|^{-K}\right).
\]
This estimate allows fixed prime divisors of a form. Uniformity
in the unit functions permits taking their expectation after the
correlation bound. Let \(n\to\infty\), then \(K\to\infty\),
then \(w\to\infty\). This proves the assertion for constant phases.

\medskip\noindent
\emph{Phases.}
Induct on \(s\) simultaneously for every fixed number of sites
and every fixed list of slopes. If \(b(F)\) is the product in
\eqref{eq:main}, then
\[
 |\E_F b(F)|^2
 \le \E_{h\in V_n}\left|\E_F b(F+h)\overline{b(F)}\right|.
\]
Keep the unshifted real sign \(\nu(L_0(F))\) distinguished.
The other factors are multiplicative functions or their conjugates,
including the new factor \(\nu(L_0(F+h))\).
The phase has degree at most \(s-1\). For each \(0\le i\le r\)
the only new possible proportionality to the distinguished form
requires
\[
                A_0(B_i+A_i h)-A_iB_0=0 .
\]
There is at most one such \(h\) for each \(i\), including \(h=0\)
for \(i=0\). All new intercepts satisfy the required degree bounds.
The exceptional contribution is at most \((r+1)q^{-n}\).
The rest is uniformly \(o(1)\) by induction.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{gowers}]
For the same \(b\), let \(\mathcal C\) denote conjugation.
The \(2^a\)-th power of its Gowers norm is
\[
 \E_{\mathbf h\in V_n^a}\E_{F\in\M_n}
     \prod_{\omega\in\{0,1\}^a}
        \mathcal C^{|\omega|} b(F+\omega\cdot\mathbf h).
\]
Keep the sign at the zero vertex. For a nonzero vertex and any
\(i\), proportionality of the translated form to \(L_0\) has
probability at most \(q^{-n}\), because the subset sum
\(\omega\cdot\mathbf h\) is uniform in \(V_n\). The union of
these exceptional sets has measure at most
\((2^a-1)(r+1)q^{-n}\). For every other tuple the inner average
is \(o(1)\) uniformly by Theorem~\ref{main}, since the product
of the translated phases and their conjugates still has degree at
most \(s\). This proves the claim without an inverse theorem.
\end{proof}

\appendix
\section{The selected sign in characteristic two}\label{app:two}

Here we prove Proposition~\ref{moment} with the actual selection
\(G_D\) for \(p=2\). This gives a route to Theorem~\ref{main}
independent of any recent correlation theorem. The calculation
uses the local phase of Wang, Du and Song~\cite[Theorem 3.1,
(3.4)]{WDS} and the discriminant method of~\cite{Chen}.
We give the details in the odd-degree case needed here, where
there is no derivative factor at infinity. The use of a marked
prime and differences at the other primes is closely related
to~\cite{Du}.

\subsection{An odd-degree square fibre}
For a root \(\beta\) of \(\pi\), let \(C^{[i]}(\beta)\) be the
coefficient of \(x^i\) in \(C(\beta+x)\), and use the character
\(\psi_\pi(u)=(-1)^{\Tr_{k_\pi/\F_2}(u)}\) of
\(k_\pi=R/(\pi)\).
\begin{lemma}\label{local}
Let \(C\) be monic of odd degree \(d\), with \(C'=H^2\).
Let \(Y\) vary with \(2\deg Y<d\). For every
\(\pi^e\Vert H\) with \(e\ge2\), require \(\pi^{6e+1}\mid Y\).
Then \(\mu(C+Y^2)\) is a constant of modulus at most one,
independent of \(Y\), times
\begin{equation}\label{localformula}
 \prod_{\pi\Vert H}
 \one_{\{Y(\beta)+\sqrt{C(\beta)}\ne0\}}\,
 \psi_\pi\left(
 \frac{(Y'(\beta)+\sqrt{C^{[2]}(\beta)})^3}
      {C^{[3]}(\beta)(Y(\beta)+\sqrt{C(\beta)})}
 \right).
\end{equation}
At a zero of a denominator the whole local factor is defined
to be zero. Square roots in finite fields of characteristic
two are unique.
\end{lemma}
\begin{proof}
A repeated root occurs precisely when \(C+Y^2\) vanishes at
a root of \(H\). At a repeated prime of \(H\) this condition
is fixed. If it holds there, the constant is zero. We can
therefore compare any two squarefree values. If no such value
exists the result is immediate.

Let \(\mathcal O=W(k)\) be the unramified extension of
\(\mathbb Z_2\) with residue field \(k\). Lift \(C\) to a fixed
monic polynomial and \(Y\) to a polynomial of the same degree
bound, divisible by the product of the prescribed lifted prime
powers. This is possible by lifting the quotient. Put
\(L=\widetilde C+\widetilde Y^{\,2}\).
For squarefree reduction its roots lift to unramified
extensions by Hensel's lemma. Frobenius acts on the Vandermonde
square root of \(\disc L\) by \((-1)^d\mu(C+Y^2)\).
A factor \(1+4w\) in a unit discriminant changes this sign by
\((-1)^{\Tr_{k/\F_2}(\bar w)}\). Indeed a square root is
\(1+2x\) with \(x^2+x=w\), and the residue equation has a
solution in \(k\) exactly for trace zero. Its derivative is a
unit. In particular every unit congruent to one modulo eight
is a square, so working modulo eight and modulo unit squares
suffices for comparing the signs.

Up to fixed factors the discriminant is the product of the
norms of \(L\) in the monic factors of \(L'/d\) lifting the
pairwise coprime factors \(\pi^{2e}\) of \(H^2\). This follows
by reversing the resultant, since the leading coefficient \(d\)
is a fixed unit. For \(e\ge2\) consider the corresponding block
for \(\widetilde C'/d\) modulo eight. In its quotient algebra
\(\widetilde\pi^{\,2e}\) is divisible by two, so
\(\widetilde\pi^{\,6e}=0\). Both \(L-\widetilde C\) and
\(L'-\widetilde C'\) vanish there. Hensel uniqueness gives the
same monic block modulo eight, and its norm is unchanged.
This explains the divisibility condition in the statement.

For \(\pi\Vert H\) extend the unramified ring to residue field
\(k_\pi\). At a chosen lift of a root \(\beta\) write
\(x=t-\widetilde\beta\) and \(L=\sum_j f_j x^j\).
The corresponding monic quadratic block of the derivative has
the relation \(x^2=2(\beta_1+\gamma x)\). We have
\(\bar f_3=C^{[3]}(\beta)=H'(\beta)^2\ne0\).
Modulo four, \(x^4=0\) and the derivative equation gives
\[
              f_1+6\beta_1 f_3=0,\qquad 2f_2+6\gamma f_3=0 .
\]
Write \(L=U+2Vx\) in the block. Its coefficient of \(x\)
modulo four is \(f_1+2\gamma f_2+2\beta_1 f_3\). Consequently
\(\bar U=\bar f_0\), \(\bar V=\bar\gamma\bar f_2\), and
\(\bar\gamma=\bar f_2/\bar f_3\). The determinant of multiplication
by \(U+2Vx\) is
\[
       U^2+4\gamma UV-8\beta_1 V^2
          \equiv U^2+4\gamma UV\pmod8 .
\]
On removing \(U^2\) the residue of the coefficient of four
is \(\bar f_2^3/(\bar f_3^2\bar f_0)\). Taking the product over
the conjugate roots applies the residue trace to this coefficient,
since \(\prod(1+4w_i)\equiv1+4\sum w_i\bmod8\).
Finally
\[
 \bar f_0=C(\beta)+Y(\beta)^2,\qquad
 \bar f_2=C^{[2]}(\beta)+Y'(\beta)^2 .
\]
Taking a square root inside the absolute trace gives precisely
\eqref{localformula}. The constants from the resultant and the
unchanged blocks cancel in the comparison of any two squarefree
values. Restoring the zeros proves the lemma.
\end{proof}

\begin{remark}[Comparison with the trace formula in \cite{WDS}]
Write \(C+Y^2=U^2+tH^2\), \(U=A^2+tB^2\), \(H=E^2+tD_1^2\),
and let \(\sigma=\beta^{1/4}\). At a simple prime of \(H\),
evaluate the polynomials on the right at \(\beta\). The coefficients
of orders zero, two and three give
\[
 \begin{aligned}
 Y(\beta)+\sqrt{C(\beta)}&=(A+\sigma^2 B)^2,\\
 Y'(\beta)+\sqrt{C^{[2]}(\beta)}&=(B+\sigma D_1)^2,\\
 C^{[3]}(\beta)&=D_1^4 .
 \end{aligned}
\]
Thus the argument in \eqref{localformula} is the square of
\((B+\sigma D_1)^3/(D_1^2(A+\sigma^2B))\), which gives exactly
the trace in \cite[eq.~(3.4)]{WDS}. The additional condition at
repeated primes above is used to keep their entire contribution
constant.
\end{remark}

\subsection{Choice of the marked prime}
Keep the notation of Section~\ref{sec:moments}, with \(P_1=P\).
Here \(m-b\) is odd, so \(d=m+b\) is odd and
\[
       C_i=DP_i,\qquad C_i'=W(D,P_i)=H_i^2,\qquad
       H_i\in\M_{(d-1)/2}.
\]
Each \(H_i\) separately is a uniform monic of its degree.
This follows from the image calculation in Section~\ref{sec:density}
with no data prescribed. No independence between these polynomials
is asserted. Moreover \(H_i-H_1\) is a fixed nonzero polynomial
for \(i>1\), since its square is \(W(D,L_i)\).

The expected degree of the part of \(H_i\) supported at its
repeated primes, with multiplicity, is \(O_q(1)\). Indeed
\(\sum_\pi\sum_{e\ge2}e\deg(\pi)|\pi|^{-e}<\infty\).
The expected degree of the part supported at primes of degrees
\(\le\sqrt m\) is \(O_q(\sqrt m)\) by the same count starting at
\(e=1\). Thus, except on a set of probability \(o(1)\), the
total repeated degree over all sites is \(\le m^{2/3}\), and
\(H_1\) has a simple prime of degree \(>\sqrt m\). Such a prime
is shared with another site only on a set of probability \(o(1)\).
Indeed, each difference \(H_i-H_1\) gives \(O(m+b)\) possible primes,
and a given prime of that degree divides \(H_1\) with probability
at most \(q^{-\lfloor\sqrt m\rfloor}\). Choose an unshared simple
prime \(\pi_0\) deterministically from the \(H_i\). On the joint
selection event all prime degrees are \(\le\theta m\), and
\((D,P_i)=1\) for every \(i\), so
\(\mu(C_i)=\mu(D)\mu(P_i)\).

\subsection{Completing the average}
If the residue test has modulus \(J\), let
\[
 M=J\prod_i\prod_{\substack{\pi^e\Vert H_i\\e\ge2}}\pi^{6e+1}.
\]
On the retained set \(\deg M\le\deg J+7m^{2/3}\) and
\((DM,\pi_0)=1\) for large \(m\). Average over
\[
          P\longmapsto P+DM^2 z^2,\qquad
                           z\in V_c,\quad c=\lfloor m/3\rfloor.
\]
The change has degree at most \(b+2\deg M+2(c-1)<m-h\)
for large \(m\), where \(h\) is the fixed length of the leading
test. The change preserves each \(H_i\). In particular \(M\)
is constant on each fibre of the tuple \((H_i)_i\), and for
each fixed \(z\) this is a bijection of the retained set with
itself. This justifies averaging even though \(M\) was chosen
from the tuple. It changes \(C_i\) by \((DMz)^2\), as required
in Lemma~\ref{local}.

All unmarked simple-prime factors in \eqref{localformula},
including their powers \(e_i\), depend only on \(z\bmod\pi^2\).
Group the distinct unmarked primes using blocks with product
\(T\) of their \emph{squares} of degree at most \(c/2\).
There are \(O_l(1)\) blocks since \(2\theta m<c/4\) for large
\(m\) and their total degree is \(O_l(m)\).
Apply \eqref{cs} as in Section~\ref{sec:remove}.
The shifts are independent and uniform modulo \(\pi_0\), and
the base variable \(z\) is uniform modulo \(\pi_0^2\).

Write \(u=z(\beta)\), \(v=z'(\beta)\) at a root of \(\pi_0\).
These are independent uniform elements of \(k_{\pi_0}\), by
the Taylor isomorphism used in Section~\ref{sec:moments}.
With \(a=(DM)(\beta)\ne0\), \(a_1=(DM)'(\beta)\) and
\(b_i=\sqrt{C_1^{[i]}(\beta)}\) for \(i=0,2\), the argument of
the marked character is
\[
           \frac{(av+a_1u+b_2)^3}
                {C_1^{[3]}(\beta)(au+b_0)}.
\]
Only the first site contributes there and its exponent is one.
For any fixed differences, write \((u_\omega,v_\omega)\) for
the translated offsets at the cube vertices. Apart from
probability \(O_l(|\pi_0|^{-1})\) the \(u_\omega\) are distinct.
At a fixed \(u\) away from the poles the product of the characters
is the trace character of a polynomial in \(v\). Its cubic
coefficient is
\[
        \frac{a^3}{C_1^{[3]}(\beta)}
                  \sum_\omega\frac{1}{a(u+u_\omega)+b_0}.
\]
Conjugation has no effect on signs in this characteristic.
The displayed rational function is nonzero because each of
its simple poles occurs just once. The number of its poles and
zeros is bounded in terms of the number of blocks. Discarding
these \(u\)'s costs \(O_l(|\pi_0|^{-1})\). For the remaining
values, the complete cubic sum in \(v\) is bounded in normalized
modulus by \(2|\pi_0|^{-1/2}\) by the additive Weil bound
\cite{Weil,LN}, since the degree three is odd. The bounded
number of Cauchy--Schwarz roots preserves convergence to zero.
This proves Proposition~\ref{moment} also for \(p=2\).

\bigskip
\noindent\textit{Use of AI.} ChatGPT assisted with the development,
drafting and checking of the arguments in this manuscript.


\begin{thebibliography}{99}

\bibitem{BL} P.-Y. Bienvenu and T.~H. L\^e,
\emph{Linear and quadratic uniformity of the M\"obius function
over \(\F_q[t]\)}, Mathematika \textbf{65} (2019), 505--529.
\href{https://arxiv.org/abs/1711.05358}{arXiv:1711.05358}.

\bibitem{Car} D. Carmon,
\emph{The autocorrelation of the M\"obius function and Chowla's
conjecture for the rational function field in characteristic 2},
Philos. Trans. Roy. Soc. A \textbf{373} (2015), 20140311.

\bibitem{CR} D. Carmon and Z. Rudnick,
\emph{The autocorrelation of the M\"obius function and Chowla's
conjecture for the rational function field},
Q. J. Math. \textbf{65} (2014), 53--61.

\bibitem{RChen} R. Chen,
\emph{Short-interval M\"obius sums, Chowla correlations, and
polynomial M\"obius sums in characteristic 2},
\href{https://doi.org/10.5281/zenodo.24267751}{Zenodo 24267751}
(2026).

\bibitem{Chen} S. Chen,
\emph{Critical polynomials and factorization patterns},
\href{https://hexagonmath.org/2612.01695v1}{Hexagon 2612.01695v1}
(2026). See particularly the sections on square fibres and on
smooth critical polynomials.

\bibitem{Conn} Z. Conn,
\emph{The Chowla and twin prime conjectures over \(\F_q[T]\) in
characteristic 2},
\href{https://hexagonmath.org/2612.01091v1}{Hexagon 2612.01091v1}
(2026).

\bibitem{Du} C. Du,
\emph{Uniform exponential bounds for Chowla correlations with
varying shifts over every finite field of characteristic two},
\href{https://hexagonmath.org/2612.01386v1}{Hexagon 2612.01386v1}
(2026).

\bibitem{GWX} H. Gou, V.~Y. Wang and M.~W. Xu,
\emph{Landau's problems through ratios of \(L\)-functions},
\href{https://arxiv.org/abs/2611.18825}{arXiv:2611.18825} (2026).

\bibitem{KMT} O. Klurman, A.~P. Mangerel and J. Ter\"av\"ainen,
\emph{Correlations of multiplicative functions in function fields},
Mathematika \textbf{69} (2023), 155--231.
\href{https://arxiv.org/abs/2009.13497}{arXiv:2009.13497}.

\bibitem{LN} R. Lidl and H. Niederreiter,
\emph{Finite Fields}, 2nd ed., Encyclopedia of Mathematics and
its Applications 20, Cambridge University Press, 1997.

\bibitem{Meilin} T. Meilin,
\emph{Orthogonality of the M\"obius function to polynomials with
applications to linear equations in primes over \(\F_p[x]\)},
\href{https://arxiv.org/abs/2402.02480}{arXiv:2402.02480} (2024).

\bibitem{Meilin2} T. Meilin,
\emph{Orthogonality of non-pretentious functions to polynomials
over function fields},
\href{https://arxiv.org/abs/2509.12755v2}{arXiv:2509.12755v2}
(2026).

\bibitem{MR} L. Mili\'cevi\'c and \v Z. Ran{\dj}elovi\'c,
\emph{M\"obius function is strongly orthogonal to polynomial
phases over \(\F_p[t]\)},
\href{https://arxiv.org/abs/2512.17633}{arXiv:2512.17633} (2025).

\bibitem{Rosen} M. Rosen, \emph{Number Theory in Function Fields},
Graduate Texts in Mathematics 210, Springer, 2002.

\bibitem{SS} W. Sawin and M. Shusterman,
\emph{On the Chowla and twin primes conjectures over \(\F_q[T]\)},
\href{https://doi.org/10.4007/annals.2022.196.2.1}{Ann. of Math. (2)
\textbf{196} (2022), 457--506}.

\bibitem{Voj} V. Vojdanovski,
\emph{Ordinary Chowla correlations of all orders},
\href{https://hexagonmath.org/2612.02033v2}{Hexagon 2612.02033v2}
(2026).

\bibitem{WDS} H. Wang, C. Du and X. Song,
\emph{Chowla correlations of the M\"obius and Liouville functions
in \(\F_q[T]\) over finite fields of characteristic 2},
\href{https://hexagonmath.org/2612.01205v1}{Hexagon 2612.01205v1}
(2026).

\bibitem{Weil} A. Weil, \emph{On some exponential sums},
Proc. Natl. Acad. Sci. USA \textbf{34} (1948), 204--207.

\end{thebibliography}
\end{document}